\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{An absolute-regularity threshold for longest increasing subsequences}
\author{requirebuzz}
\date{}
\begin{document}\maketitle
\begin{abstract}
For two-sided stationary real sequences with nonatomic marginals, we characterize the nonincreasing upper envelopes on absolute regularity that guarantee a universal square-root law for the strict longest increasing subsequence. The condition is summability of $(r b(r))^{2/3}$ over dyadic $r$. The limit incorporates a factor for repeats. When the condition fails, a single sequence with uniform marginals and absolutely continuous finite-dimensional laws has almost surely divergent square-root-normalized length. For sequences with no ties, absolute regularity alone gives the Plancherel bulk limit in normalized cumulative row lengths.
\end{abstract}

Write $\beta(r)$ for total variation distance between the joint past $(X_i)_{i\le0}$ and future $(X_i)_{i\ge r}$ and the product of their laws. Let $L_n$ count the length of the longest strictly increasing subsequence, and let $G_k(n)$ denote the largest total length of $k$ disjoint increasing subsequences. We use $r$ dyadic to mean $r=1,2,4,\ldots$.
\begin{theorem}\label{thm}
Let $b:\mathbb N\to[0,1]$ be nonincreasing and let $S=\sum_{r\ {\rm dyadic}}(rb(r))^{2/3}$. If $S<\infty$, every stationary real sequence with nonatomic marginal and $\beta\le b$ satisfies, almost surely and in $L^1$,
\[
 \frac{L_n}{\sqrt n}\ \longrightarrow\ 2\sqrt{\theta},\qquad
 \theta=\mathbb P(X_0\ne X_{-j}\text{ for every }j\ge1).
\]
If $S=\infty$, a stationary sequence with $\beta\le b$, uniform marginal and absolutely continuous finite-dimensional laws satisfies $L_n/\sqrt n\to+\infty$ almost surely. Thus the criterion is a condition on an entire envelope class, not a necessary condition for an individual sequence.
\end{theorem}
\begin{theorem}\label{bulk}
If $\beta(r)\to0$ and there are almost surely no ties, then for $G_k^*(n)$ of uniform permutations of size $n$,
\[
 \frac1n\sup_{k\ge1}|G_k(n)-G_k^*(n)|\to0
\]
almost surely and in $L^1$, under any joint coupling with those permutations.
\end{theorem}
The exponents $2/3$ and $3/4$ also arise in the independent weighted-lattice and Poisson setting of Baslingker--Spivak--Vir\'ag \cite{BSV}. Here the multiscale bound allows arbitrary dependence between scales, and the model is a stationary sequence with an imposed dependence envelope. The deterministic dynamical model of Iwao--Nakamura--Nakano \cite{INN} is different: a fully observed nonatomic future determined by the present does not meet absolute regularity.

\section{Independent fixed-length blocks}
For independent identically distributed blocks of length $M$, put $D=\mathbb E\#\{X_1,\ldots,X_M\}$. Transform the marginal to uniform; this preserves strict order almost surely. Divide the value range into $q$ equal bands and retain the first point in each occupied band of each block. If the occupancy probabilities are $p_i$, then $D_q=\sum_i p_i\to D$. In a fixed band the retained points, read over the $B$ blocks, are Bernoulli-thinned iid continuous points. Given $m$ points their relative order is uniform; the classical Ulam law and its moment convergence \cite{BDJ}, together with $\mathbb P(L\ge k)\le (Bp_i)^k/(k!)^2$, give the limit $2\sqrt{p_i v}$ on a deterministic fraction $v$ of the blocks, in probability and mean after division by $\sqrt B$. Assign disjoint consecutive block windows of fractions $p_i/D_q$ to the bands in order to get the lower bound $2\sqrt{D_q}$. For the upper bound round each band window outward to the nearest endpoints of a fixed partition into $K$ time intervals. There are finitely many possibilities, and their total length with multiplicities is at most $1+2q/K+o(1)$. Cauchy--Schwarz gives the upper bound $2\sqrt{D_q(1+2q/K)}$ as $B\to\infty$. Take $K\to\infty$.

For the points discarded in the initial reduction, list distinct values in each band in their order of first appearance in each block. Apart from at most one point per visited block-band, an increasing path uses only values on the extra lists. Sorted by first-appearance position within the block, these values occur on increasing subsequences of thinned iid lists. Their expected total contribution is at most $C\sqrt{BM(D-D_q)}$ by the factorial bound and Cauchy--Schwarz across the $M$ positions. The other points can be replaced by the representative in each visited band; discard at most $q-1$ extra representatives arising from blocks traversed by a band change to make the resulting indices strictly increasing. Send $q\to\infty$. The normalized length tends to $2\sqrt{D/M}$ in mean. It also tends to that constant almost surely: if $L^{(-i)}$ deletes block $i$, one optimal path gives $\sum_i(L-L^{(-i)})^2\le ML$. The independent-variable variance inequality yields $\operatorname{Var} L\le M\mathbb EL=O_M(\sqrt{BM})$. Take increasingly fine geometric subsequences and use monotonicity. For blocks with the original marginal law, stationarity gives $D/M\to\theta$ by counting first occurrences and using Ces\`aro means.

\section{A multiscale path estimate}
\begin{lemma}\label{multi}
Each layer $j$ has $B_j$ equispaced times in $(0,1)$ and independent observations, each absent or present with probability $p_j'\le p_j$, with a common nonatomic mark law $\nu_j$ conditional on presence. The layers need not be independent. Let $N_j=B_jp_j$ and choose $a_j>0$ with $\sum_j a_j\le1$ and $\sqrt{N_j}\ge a_j^{-1/2}$. Suppose the maximum multiplicity of the rounded dyadic numbers
\[
 t_{0,j}=\lfloor(\sqrt{N_j}a_j^{1/4})^{-1}\rfloor_2
\]
is bounded. Here $\lfloor x\rfloor_2$ is the greatest integer power of two at most $x$. For any finite collection of layers and $u_j\ge0$, there are residuals $R_j\ge0$ with $\mathbb E R_j\le C(1+|\log a_j|)e^{-u_j}$ such that, on every common increasing path $f$,
\begin{equation}\label{path}
 \sum_j \frac{a_j^{3/4}}{\sqrt{N_j}}
 [H_j(f)-C(1+|\log a_j|)u_j-R_j]\le C ,
\end{equation}
where $H_j$ is its point count. The constant depends only on the multiplicity bound.
\end{lemma}
Use the distribution function of $\sum a_j\nu_j$ augmented to a nonatomic probability. It preserves the order of all sampled marks almost surely and gives $\sum a_j\nu_j\le dy$ in the new coordinates. Every finite increasing path can be interpolated to a continuous nondecreasing function from $(0,0)$ to $(1,1)$. For a dyadic interval $I$ of length $t$, increment $A$, and mean slope $\lambda=A/t$, let $D_I$ be the maximal deviation from its chord divided by $A$ (zero if $A=0$), and set $e_I=\sqrt{\lambda}D_I^2$. Then
\begin{equation}\label{energy}
 \sum_I |I| e_I\le C .
\end{equation}
Indeed $h_I=\sqrt{tA}$ and $d_I=|A_L-A_R|/A$ satisfy $h_I d_I^2\le8(h_I-h_L-h_R)$ by concavity. Along a descending chain, stop estimating chord increments separately when $d_K\ge1/2$ and bound the remaining deviation by $A_K\le 2 A_Kd_K$. Before stopping the mass shrinks by at least the factor $3/4$ per step, so the deviation divided by $A_I$ and multiplied by $\sqrt{h_I}$ is bounded by $2\sum_k [2^{1/4}(3/4)^{3/4}]^k\sqrt{h_K}d_K$. Cauchy--Schwarz, summation over descendants and then over $I$, and telescoping prove \eqref{energy}.

For a layer suppress the index, and use cell sizes $t=zt_0$ where dyadic $z$ decreases from $\lfloor a^{-1/4}\rfloor_2$ to the least dyadic $z\ge a^{3/4}$. Start with all cells of the first size. Stop a cell if
\begin{equation}\label{stop}
 (z\le1\text{ or }\lambda\le z^{-2}),\qquad
 e_I\min(1,\sqrt\lambda)\le a z^{-4/3};
\end{equation}
bisect otherwise, and stop unconditionally at the final size. Partition times by half-open intervals. At fixed $z$, let $q_j$ be the total length of stopped cells in layer $j$, and put $L=\max(1,\lfloor z^{-4/3}\rfloor_2)$. The coarse length $Lt$ is at most one since $t_0\le a^{1/4}$. For $z<1/2$ each stopped cell has a parent failing the second inequality. The bounded multiplicity of $t_0$ and \eqref{energy} imply
\begin{equation}\label{mass}
 \sum_j a_jq_j\le C/L.
\end{equation}
For larger $z$ the same bound is immediate.

For a nonfinal cell with $\lambda\ge u_0=\lfloor a^4\rfloor_2$, take $u=\lfloor\min(1,\lambda)\rfloor_2$. Round the vertical endpoints outward to a grid of spacing $t\sqrt a\,u/16$, defining a vertical interval $J$. Take within $J$ the strip of relative vertical width $C\sqrt a(1+z^{-2/3}u^{-1/2})$ about the rounded chord; relative width is measured in units of $|J|$. The bounds \eqref{stop} and the rounding show that this covers the path. For each fixed mark in $J$ the permitted horizontal interval has length at most $Ct\sqrt a(1+z^{-2/3}u^{-1/2})$. Its grid cardinality is at most $B_j$ times its length plus one. Thus the expected number in this deterministic strip is at most
\[
 C N_j t\sqrt a(1+z^{-2/3}u^{-1/2})\nu_j(J)+p_j\nu_j(J).
\]
At a fixed $u$, the $J$'s within each layer have bounded overlap, since their padding is at most a fixed fraction of their true length, bounded by $tu/16$ and the true length is at least $tu$. For $u<1$ all affected cells lie in the maximal dyadic intervals of slope at most $2u$; those intervals are disjoint in their interiors with total vertical image length at most $2u$. Enlarging each image by a fixed factor covers the padded images of its contained cells. Therefore $\sum_j a_j\sum_{I\text{ at }u}\nu_j(J)\le Cu$; the case $u=1$ uses total mass. Since $u\le z^{-2}$ for $z>1$, the first part of the expected cost, multiplied by $a^{3/4}/\sqrt N$, sums to $O(z^{1/3})$ for $z\le1$, and $O(z^{-2/3})$ for $z>1$. The grid error sums to $O(\sup_j a_j^{1/4})$ at fixed $z$ because $a^{3/4}p_j/\sqrt N\le a^{5/4}$. Here in the active range $a\le A_z=\min(1,z^{4/3},z^{-4})$, up to an absolute factor for endpoint rounding. This is summable over dyadic $z$.
If $\lambda<u_0$, use a rectangle of height $O(ta^4)$: $\sum_I\nu_j(J)\le Ca^3$ by $\nu_j\le dy/a$. At the final level use all rounded rectangles with vertical rounding step $t\sqrt a\,u_0/16$; the same sum is at most $1+Ca^3$. Their normalized costs multiply these bounds by $C(z\sqrt a+a^{5/4})$. In the small-slope case sum using $z\le a^{-1/4}$; in the final case use $z\le2a^{3/4}$. Then sum over layers using $\sum a_j\le1$.

At each $z$ encode the stopped cells and their rounded regions with a prefix code. The cell set costs $O(1+(q_j/t)\log(e/q_j))$ bits, using a self-delimiting count and the rank among subsets of that cardinality. Encode the vertical heights of all coarse-grid endpoints at precision $t\sqrt a$, by dyadic bisection: predict each midpoint from its parent's chord and encode the rounded residual. Encode the heights of endpoints of selected fine cells by prediction from their coarse chords in the same way. For a parent $K$ of length $r=Rt$, the integer residual is
\[
 O(1+R\sqrt{e_K/a}\,\lambda_K^{3/4}).
\]
The cost of a signed integer $v$ is $O(\log(2+|v|))$. Multiply costs by $a^{3/4}/\sqrt N\asymp at/z$. At fixed $R$, the sums over coarse parents of $ar$, $ar\lambda_K$ and $re_K$ are bounded by constants, using \eqref{energy} and the multiplicity bound. Logarithmic concavity gives cost $O((1+\log R)/(zR))$, hence $O((1+\log L)/(zL))$ summed over dyadic $R\ge L$. For selected fine endpoints the total weight $at$ is $O(1/L)$ by \eqref{mass}. Each coarse parent has at most $2L$ fine endpoints; the weighted sums with the additional factors $\lambda_K,e_K/a$ are again $O(1)$. This gives the same cost. The cell-set term has the same bound, by concavity and $t\le1/L$.

Refining the heights and recording the type of strip or rectangle costs $O(1+\log(1/u))$ per cell, with $u=u_0$ for rectangles. At the initial and final levels $1+|\log a|=O(1+|\log z|)$, sufficient by \eqref{mass}. Otherwise consider a parent $K$ that failed \eqref{stop}. If the child slope is at least $\lambda_K/4$, a failure of the first inequality implies $\lambda_K>1/(4z^2)$, and the precision cost is $O(1+\log^+z)$. For failure of the second inequality, \eqref{energy} gives $\sum at\max(1,\lambda_K^{-1/2})\le C z^{4/3}$ over such children, so concavity and \eqref{mass} bound the normalized cost by $C(1+|\log z|)/(zL)$. If the child's slope is less than $\lambda_K/4$, the parent's midpoint deviation gives $e_K\ge c\sqrt{\lambda_K}$. Failure of the first inequality then implies $e_K\ge c/z$ and $\sum ta\log(e/a)\le Cz\sup_{a\le A_z}a\log(e/a)$. Failure of the second implies $\lambda_K\ge ca z^{-4/3}$, hence $\sum ta\log(e/a)\le C z^{2/3}\sup_{a\le A_z}\sqrt a\log(e/a)$. Each is bounded by $C(1+|\log z|)/L$ before the additional factor $1/z$. These normalized costs sum over dyadic $z$.

For a fixed codeword the region count $Y$ is a sum of independent indicators inside a layer and satisfies $\mathbb E e^{Y-(e-1)\mathbb EY}\le1$. By Kraft's inequality, the supremum of the positive excess after subtracting the code length in nats and $u_j$ has expectation at most $e^{-u_j}$, by integrating its exponential tail. This is applied at each of $O(1+|\log a_j|)$ levels. The sum of the excesses is $R_j$. The deterministic expected-cost and code-cost estimates just proved apply to whichever regions cover the path; they do not assume independence after a region has been selected. This proves Lemma \ref{multi}.

\section{Coupling to independent blocks}
Extend a length-$n$ sample to the next dyadic $P$ and successively split blocks from length $2m$ into independent blocks of length $m$, stopping at a fixed dyadic $M$. At each split leave the left half fixed. There is one coupling with a genuinely independent right half such that the old and new suffixes from position $j$ onwards disagree with probability at most $\beta(j)$ simultaneously for all $j$. Construct it by coupling the two laws, namely the actual joint law and the product law. Start with $j=1$ and couple the common part of their projections to left half and right suffix, lifting by regular conditional laws to full vectors. Remove the used measures and repeat for $j=2,3,\ldots,m+1$. At each coarser projection the used masses project identically, so the total mass coupled at that projection reaches precisely the overlap of the original two projected laws. The final left-only projection couples all mass. Apply independent copies of such kernels in the different parent blocks of a given scale. For an increasing path of the original sample charge its deleted points to the first level at which the point changes; for the reverse comparison use the last change on a path of the final sample. The marked point charged in either direction belongs to the same fixed path throughout the relevant count.

Bundle right-half positions $j$ by $r\le j<2r$, for $r$ dyadic. Write $m=2^\ell r$. At each fixed $\ell$, in each bundle average over a single uniformly selected position, shared across all parents of the layer. Conditionally on this independent position selection, marked changed points have iid trials over the equispaced parent times, with probability at most $b(r)$ and nonatomic marks given a change. Marks are old or new values depending on comparison direction. Most importantly the chosen optimal path does not depend on the position-sampling randomization; summing the actual path edits is the expectation of the layer counts times the bundle size, at most $r$. A shared path across layers is therefore admissible for Lemma \ref{multi}.

Put $d_r=rb(r)$, $y_r=2^{\ell/2}r/\sqrt P$, $N_r=d_r/(2y_r^2)$ and $W=\sum d_r^{2/3}$ over the layers in use, omitting zero terms. Set $a_r=d_r^{2/3}/W$. The normalization of a bundle is $2^{-\ell/2}y_r$ and $y_r\sqrt{N_r}=W^{3/4}a_r^{3/4}/\sqrt2$. Before rounding, $t_{0,r}$ is a fixed multiple of $y_r/a_r$; consecutive ratios are at least $2^{1/3}$ since $d_{2r}\le2d_r$. Apply Lemma \ref{multi} with $u_r=0$ on layers with $\sqrt{N_r}\ge a_r^{-1/2}$. On others write $v=y_r/W^{3/4}$. If $v\le1$, then $a_r^{3/4}\ll v^{3/5}$ and the one-layer expected LIS bound $C\sqrt{N_r}$ suffices. If $v>1$, the expected point count bounds the cost by $y_r N_r\ll W^{3/4}/v$. These geometric sums give an expected normalized difference at most
\begin{equation}\label{coupcost}
 C\sum_{\ell\ge0}2^{-\ell/2}
 \left(\sum_{\substack{r\ {\rm dyadic}\\M\le2^\ell r\le P/2}}d_r^{2/3}\right)^{3/4}.
\end{equation}
In particular it tends uniformly to zero as $M\to\infty$ when $S<\infty$. Taking $M=1$ also yields
$\mathbb E L_n\le C\sqrt n(1+(\sum_{r\le n}d_r^{2/3})^{3/4})$.

For the almost-sure comparison, use $n=\lfloor(1+1/k)^h\rfloor$ for fixed $k$, omitting repeats. The repetition count of the padded size $P$ is bounded in $h$. In the weights replace $W$ by $W_\ell=\sum_{2^\ell r\ge M}d_r^{2/3}$, so the active weights sum to at most one. For $y\ge d_r^{1/3}$ use the point count; $\sum_P yN\ll d_r^{2/3}$ over this range, giving summable expected normalized costs over $P,\ell,r$. Otherwise take $u=3\log(e+1/y)$. Since $a_r\ge y^2/S$, $1+|\log a_r|\ll_S\log(e+1/y)$. Multiplying the residual expectations by $y$ and summing $P$ costs at most
\[
 C_S\sum_{P:\ y<d_r^{1/3}} y^4\log(e+1/y)\ll_S d_r^{2/3}.
\]
On layers below the lemma threshold the factorial bound gives $\mathbb P(L>C\sqrt N+u)\le C e^{-u}$, so their excesses are summable in the same way. These estimates remain true after averaging over the position sample. All finite couplings may be placed over the original process by conditional laws; summability makes the normalized residuals tend to zero almost surely. The deterministic costs added at fixed $\ell$ are bounded by $C_S\sum_y(y\log^2(e+1/y)+y^{3/5})$, using the small-layer bound $\sqrt{d_r}\ll W_\ell^{3/10}y^{3/5}$. The numbers $y$ form a geometric progression and the maximum in the range $y<d_r^{1/3}$ tends to zero at fixed $\ell$ because $d_r\to0$. The sum over $\ell$ with weights $2^{-\ell/2}$ tends to zero by dominated convergence. Thus the limit superior of the normalized difference is at most $C\sum_\ell2^{-\ell/2}W_\ell^{3/4}$, tending to zero with $M$. The fixed-$M$ independent-block proof applies also to this family of coupled samples: its geometric-subsequence variance bounds are summable without any coupling consistency between $n$. Finally let $k\to\infty$ and interpolate by monotonicity. This proves the convergent half of Theorem \ref{thm}.

\section{A single stationary counterexample}
Assume $S=\infty$. Set $b_0(s)=\min(b(s),1/s)$. The truncated sum still diverges. Restrict to powers of a sufficiently large dyadic constant $R$; nonincrease of $b_0$ bounds the discarded dyadic terms between powers by a constant multiple of the first term, so the sum still diverges. Keep only scales $s$ with $b_0(Rs)\le b_0(s)/2$. Between kept scales $sb_0(s)$ grows by at least $R/2$ at each step, so discarded runs have total $(sb_0(s))^{2/3}$ controlled by the next retained term. An infinite terminal run is impossible since $sb_0(s)\le1$. Thus the sum remains divergent and $b_0$ at retained scales decays at least geometrically.

For each retained $s$ and integer $t$ independently propose an interval $[t,t+s)$ with probability $p_s=c b_0(s)/s$ with small fixed $c>0$. At each site use the longest proposed interval that covers it, with ties resolved by earliest start, and independent uniform noise if none covers. A proposed interval has independent uniform label $Y$ in $[0,1]$; at relative integer position $j$ use the value $Y+\eta_s(j+U_j)/s$, with independent uniform $U_j$ and $\eta_s>0$ fixed below. Local coverage is almost surely finite since $\sum_s sp_s<\infty$. The construction is stationary and has absolutely continuous finite-dimensional laws because after conditioning on the proposals and labels, every coordinate has its own independent noise of positive width. Couple the future to a version using independent copies of all proposals starting at nonpositive times. It agrees unless an old or new such proposal reaches the future. Hence $\beta(r)\le2\sum_{s\ge r}sp_s\le4c b_0(r)\le b(r)$, by geometric decay at the retained scales. Transforming the marginal by its distribution function preserves strict order and gives uniform marginals with absolutely continuous finite-dimensional laws: the original joint law is absolutely continuous with respect to the product marginal law because the coordinate marginal densities are positive almost everywhere relative to those marginals.

Partition retained scales into successive finite groups with $W=\sum_s (sb_0(s))^{2/3}\ge k$ in group $k$, choosing all groups consecutively. Write $d_s=sb_0(s)$ and set
\[
 \delta_s=\epsilon d_s^{1/3}/\sqrt W,\qquad
 w_s=(p_s\delta_s)^{-1/2}.
\]
Then $\sum_s\delta_s^2=\epsilon^2$. If $s'>s$ are in the group, $w_{s'}/w_s\ge(s'/s)^{1/3}$, since $w_s$ is proportional to $s/d_s^{2/3}$ inside the group. We use the scales in descending order within $[1,n+1)\times[0,1]$. In a live rectangle of width $T$ and height $H$, write $V=\sqrt{TH}$. Divide both axes proportionally into $\lfloor V/w_s\rfloor$ equal pieces and use the diagonal subrectangles, each of parameter between $w_s$ and $2w_s$. Each tries the candidate starts in its central third of normalized times $x$, looking for a proposal with normalized mark $y$ satisfying $|y-x|\le\delta_s$. With $T\ge20$, each subrectangle has at least $T/4$ candidate times and success probability bounded below: each trial succeeds with probability $2p_s\delta_s H$, and $p_s\delta_s TH\ge1$. The subrectangle trials are conditionally independent given higher-scale decisions. Mark a successful interval and keep the lower-left and upper-right subrectangles before and after it; on failure keep the original subrectangle. Impose $s/T+\eta_s/H\le\delta_s^2$. Each child has parameter at least a fifth of its parent's and the sum of the child parameters is at least $(1-C\delta_s^2)$ times the parent's. This follows by expanding $1-\sqrt{xy}-\sqrt{(1-x)(1-y)}$ as half the sum of two squared differences; the middle-third condition controls the derivatives in the endpoint displacement. The large scale spacing ensures all rectangles are available at the next scale. Thus their total parameter stays above $c_0\sqrt n$, and the marked intervals concatenate in both time and value.

For each fixed group, ratios $H/T$ stay within fixed multiples of $1/n$, since geometric subdivision preserves the ratio and each successful step changes it by a factor $1+O(\delta_s)$. For $n$ sufficiently large every absolute time width, $s/T$ condition and the condition $s<n^{1/4}$ hold. The vertical condition holds if $\eta_s\le n^{-3}$, also for $n$ sufficiently large. Choose increasing thresholds $n_k$ so that all these conditions hold for group $k$ whenever $n\ge n_k$ and $\eta_s\le n^{-3}$. Enlarge each $n_k$ so that the exponential tail for the independent successes in each stage gives failure probability at most $n^{-1}$ for all stages combined. Each stage has at least $c_0\sqrt n/(2w_s)$ trials. Set $\eta_s=n_{k+1}^{-3}$ for group $k$. This makes one fixed process and works throughout $n_k\le n<n_{k+1}$. With the stated probability the marked intervals have total length
\[
 H_* \ge c_1\sqrt n\sum_s s/w_s=c_1\sqrt{c\epsilon}\sqrt n\,W^{3/4}.
\]

It remains to discard marked intervals overwritten by other proposals. During search expose only success/failure and the successful marks. Conditional on this adaptive history, the unselected proposals remain independent, each either unexamined or subject to one failed test. A failed test raises its proposal probability by at most the factor $(1-p_s)^{-1}\le2$. A marked interval of length $l$ can only be ruined by one of length $s\ge l$, with at most $2s$ candidate starts. The conditional expected fraction ruined by lengths $s\ge n^{1/4}$ is $O(n^{-1/4})$, since $\sum_{s\ge n^{1/4}}sp_s\ll n^{-1/4}$. For shorter proposals, sum each occurrence indicator times the lengths of the marked intervals it could ruin. The coefficient is at most $3s$ by disjointness of the marked intervals and because their lengths are at most $s$. Conditional mean is at most $4H_*\sum_{s\ge \min \text{group}}sp_s=o(H_*)$ and variance is at most $3n^{1/4}$ times the mean. Markov for the long proposals and Chebyshev for the short ones give conditional probability $O(n^{-1/4})$ of losing more than half, when $H_*\gg\sqrt n$. These error probabilities, and the original shortfall probability $n^{-1}$, are summable along dyadic $n$. Borel--Cantelli and monotonicity give divergence for every $n$, since $W\ge k\to\infty$. This proves the divergent half of Theorem \ref{thm}.

\section{Normalized cumulative row lengths}
We establish Theorem \ref{bulk} first on iid length-$M$ blocks, with $B$ blocks of size $M$. As before retain one point per band in each block. The expected edit cost is $B(M-D_q)$ and bounds the change of every $G_k$. Compare to a model with the same individual band laws but independent bands. Restrict each of the $k$ paths to use at most one point per block, at loss at most $k(q-1)$: each extra representative on one block is charged to a band change on its path. Such constrained paths are obtained by maximizing over all allocations of consecutive, successive block intervals to bands for each path. At fixed allocation, the optimized sums over the bands have the same expectation in the two models because each band optimization depends only on that band's variables. Replacing one whole block changes this sum by at most $q$, so each deviation larger than $\epsilon B$ has probability at most $2e^{-2\epsilon^2B/q^2}$. For $k\le C\sqrt{BM}$ there are at most $(B+1)^{O(q\sqrt{BM})}$ total allocations and indices, so the maxima differ by $o(B)$ uniformly in this range almost surely and in mean, for fixed $M,q$.

In the independent-band model replace each Bernoulli cell by Poisson points with mean $p_i$, giving the same mark law and uniform within-block times. At expected cost $O(p_i^2)$ per cell, the mark of a singleton can be preserved. Within-block reordering does not change paths with the block constraint. In the Poisson model first retain at most one point per cell; the same $k(q-1)$ estimate then compares constrained and free optima. Since $p_i\le M/q$ the total edit cost is $O(BM^2/q)$. Conditional on the total count, the Poisson points have iid independent times and marks, giving a uniform permutation. Couple that count to size $BM$ by additions or deletions in a common iid list, with expected cost $B(M-D_q)+O(\sqrt{BM})$. For $k>C\sqrt{BM}$ use monotonicity and saturation of the comparison permutation. The probability its longest decreasing subsequence exceeds $C\sqrt{BM}$ decays exponentially in $\sqrt{BM}$ for large fixed $C$ by the factorial bound, and Greene's theorem \cite{Greene} identifies $G_k$ with the top-$k$ cumulative row sum. Thus send $B\to\infty$ then $q\to\infty$ for the mean comparison. The original block optima and any uniform reference simultaneously concentrate across $k$ by bounded differences (bounds $M$ and $1$), so the claim is almost sure as well.

For a general absolutely regular process use length-$M$ blocks separated by gaps of length $g$. Delete the gaps. At each block couple its law conditionally on the past before its preceding gap to its unconditional law using a new independent uniform random coordinate and a maximum-coupling kernel. The copies are iid because each is independent of that past and all prior auxiliary randomness, and the mean mismatch probability is at most $\beta(g+1)$. The mismatch process is stationary and ergodic under the block shift: the original sequence is mixing by absolute regularity, the independent uniforms are mixing, and the mismatch indicators are factors of their product. Thus the mismatch frequency converges almost surely and in mean to its expectation. The normalized edit cost has limit superior at most $g/M+\beta(g+1)$, and the comparison permutation of the reduced size can be compared with a uniform permutation of full size at the count difference. Send $n\to\infty$, then $g\to\infty$ with $M/g$ tending to infinity. This proves Theorem \ref{bulk}. In particular normalized cumulative row sums have the classical Plancherel limit, by the limit shape for uniform permutations \cite{VK,LS}.

\noindent AI tools used: ChatGPT

\begin{thebibliography}{9}
\bibitem{BDJ} J. Baik, P. Deift and K. Johansson, On the distribution of the length of the longest increasing subsequence of random permutations, J. Amer. Math. Soc. \textbf{12} (1999), 1119--1178, \href{https://arxiv.org/abs/math/9810105v2}{arXiv:math/9810105v2}.
\bibitem{BSV} J. Baslingker, D. Spivak and B. Vir\'ag, The shape function of last passage percolation up to constants, \href{https://arxiv.org/abs/2611.24319v1}{arXiv:2611.24319v1}, 2026.
\bibitem{Greene} C. Greene, An extension of Schensted's theorem, Adv. Math. \textbf{14} (1974), 254--265.
\bibitem{INN} S. Iwao, F. Nakamura and Y. Nakano, Longest increasing subsequences of dyadic-type chaotic orbits, \href{https://arxiv.org/abs/2608.24575v2}{arXiv:2608.24575v2}, 2026.
\bibitem{LS} B. F. Logan and L. A. Shepp, A variational problem for random Young tableaux, Adv. Math. \textbf{26} (1977), 206--222.
\bibitem{VK} A. M. Vershik and S. V. Kerov, Asymptotics of the Plancherel measure of the symmetric group and the limiting form of Young tableaux, Dokl. Akad. Nauk SSSR \textbf{233} (1977), 1024--1027.
\end{thebibliography}
\end{document}